\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,45,68}
\definecolor{sea}{RGB}{3,93,91}
\definecolor{rust}{RGB}{151,66,30}
\hypersetup{pdftitle={A fixed two-variable matrix pencil with universal minimum-rank schemes},pdfauthor={},pdfsubject={Integral determinantal schemes, matrix invariants and Hessians},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cO}{\mathcal O}
\newcommand{\cD}{\mathcal D}

\newcommand{\zz}{\mathbf 0}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doo}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{sea}\rule{\linewidth}{1.1pt}}\par
\vspace{4mm}
{\LARGE\bfseries\color{ink} A fixed two-variable matrix pencil\\[3pt]
with universal minimum-rank schemes\par}
\vspace{4mm}
{\color{sea}\rule{\linewidth}{.45pt}}
\end{center}
\begin{abstract}
Two fixed $s$ by $s$ integer matrices $M_1,M_2$ span a plane of nilpotent matrices over every field. For a fixed positive integer $c$, the pencil $I_{sn}+M_1\otimes X+M_2\otimes Y$ has rank at least $cn+1$ on all pairs of $n$ by $n$ matrices over every field. Every commuting substitution gives an invertible matrix. As $n$ varies, the entire scheme of pairs attaining this bound realizes every finitely presented affine scheme over $\mathbb Z$ times $\mathrm{PGL}_n$, equivariantly and after arbitrary base change. Only the size varies. Two free matrix arguments are optimal for this conclusion.

At equality the two arguments are locally conjugate separately to fixed nilpotent forms in each size. Together they span the full matrix algebra by words of length $O(\log n)$. Traces of words of length $O(\log\log n)$ generate the coordinate ring of the quotient over every base ring. Both orders are sharp along infinite sequences.

We also construct a fixed cubic whose full Hessian, after differentiation and prescribed matrix substitution, has the same minimum-rank schemes over the integers. A directed triangle of matrix units gives the missing pivots in characteristic two. Integral attainment is undecidable even on a sequence of smooth schemes with rational geometric fibres and solutions over both $\mathbb Z[1/2]$ and $\mathbb Z[1/3]$.
\end{abstract}

\clearpage
\markboth{Contents}{}
\tableofcontents
\clearpage
\section[The main results]{The main results}

Fix a square affine linear pencil in two letters. Allow the letters
to range over all matrices of the same size. At what sizes is the
rank small, and how much geometry can the set of those pairs have?
There is a substantial difference between changing the coefficients
to encode a given variety and keeping the coefficients fixed. In the
second problem the integer giving the size must carry the equations
of the variety. Furthermore, conjugating a solution always gives
another solution. We will account exactly for this symmetry.

Write $I_j(T)$ for the ideal generated by all minors of order $j$
of a matrix $T$ over a commutative ring. We use $I_0(T)=(1)$ and
take the ideal to be zero if the order exceeds a dimension. Unless a
base is specified, schemes and products are over $\Z$. Let $X,Y$ be
the two coordinate matrices on $\Mat_n^2=\A^{2n^2}$ and write
\begin{equation}\label{eq:pencil}
 M_n=M_0\otimes I_n+M_1\otimes X+M_2\otimes Y.
\end{equation}
The coefficient matrices have a common size $s$. All the minors
below are ordinary commutative determinants in the entries of
the arguments. For a positive integer $c$ put
\[
 k_n=cn+1,\qquad
 \cD_n=V(I_{k_n+1}(M_n))\ \subset\ \Mat_n^2.
\]
The group $\PGL_n$ acts by simultaneous conjugation. This preserves
the ideal because it acts on the pencil by invertible operations.

\begin{theorem}[A fixed pencil]\label{thm:main}
Given any integer $b_0\ge1$, there exist $s,c$ and
$M_0=I_s$, $M_1,M_2\in\Mat_s(\Z)$ with the following properties.
The last two matrices span a plane of nilpotent matrices over
every field.
\begin{enumerate}
\item For every $n\ge 1$, $I_{k_n}(M_n)=(1)$. In particular the
rank is at least $k_n$ over every field. The pencil is invertible
over every ring whenever $X,Y$ commute or $n\le b_0$.
\item For every finitely presented affine scheme $S$ there are
infinitely many sizes $n$ and equivariant isomorphisms
\begin{equation}\label{eq:product}
              \cD_n\simeq \PGL_n\times S
\end{equation}
with left translation on the first factor. They commute with every
base change. There are no auxiliary conditions on $X,Y$.
\item There are fixed $m\ge 4$ and $d\ge 2$ such that the sizes can
be taken to be $n=mt^d$, where $t\equiv1\bmod 6$. From an explicit
binary presentation of length $b$ one obtains such an $n$ with
$\log_2 n=O(1+b)$. The construction describes the entire scheme
in every size, declaring sizes with invalid descriptions empty.
\item At every ring point of a nonempty size, $X^m=Y^2=0$ and
$X,Y$ generate the full matrix algebra over the ring. Locally on
the base their separate Jordan block sizes are respectively
\[
              (m^N),\qquad (2^{2N},1^{(m-4)N}),\qquad N=n/m.
\]
\end{enumerate}
One free matrix argument cannot give the equivariant conclusion
in part 2.
\end{theorem}

Here and below a ring has an identity and coefficient rings are
commutative. A local assertion concerning matrices on a base scheme
means Zariski locally, including for nonreduced base schemes.
A bound on rank is called a minimum when there is a point attaining
it over the field under discussion. In a size encoding $S$, the
minimum over $K$ is strictly larger than $k_n$ exactly when
$S(K)=\varnothing$. We make no formula for its larger value.

The following assertion measures how much of each solution can
be read from short products. It will also distinguish the roles
of the size and the number of variables in the presentation.
All logarithms in length estimates can be taken to base two.

\begin{theorem}[Word and trace lengths]\label{thm:length}
The pencil in Theorem~\ref{thm:main} can be chosen so that for
each nonempty size $n$ the following hold.
\begin{enumerate}
\item Words in $X,Y$ of length at most $C\log n$ span
$\Mat_n(R)$ over $R$ at every $R$-point.
\item For every base ring $B$, the $\PGL_{n,B}$-invariant functions
on $\cD_{n,B}$ are generated over $B$ by the restrictions of
ordinary traces of words in $X,Y$ of length at most
$C(1+\log\log n)$.
\end{enumerate}
Here $C$ is absolute for the pencil. Both orders are necessary
along an infinite sequence, already over a field of characteristic
zero. The invariant assertion uses the group scheme.
\end{theorem}

The quotient in \eqref{eq:product} is exact even when the base
characteristic divides $n$. The trace of a scalar matrix can
then lose the scalar. We read each scalar through an idempotent of
rank one, constructed from $X,Y$ by a fixed polynomial. We will
also see why a global choice of a basis for its image would give
the wrong functor.

\begin{theorem}[Full Hessians]\label{thm:hintro}
There is a fixed integral homogeneous cubic $F$, projectively
smooth over $\Q$ and relatively smooth along a marked linear
space over $\Z$, with the following property. Differentiate twice
in all scalar coordinates, then substitute the matrices of
Section~\ref{sec:hess} in the full Hessian. Only two coordinates
vary, each by inserting one of $X,Y$ in an off-diagonal block of
a unipotent matrix. For a constant $L$ the resulting matrix
$\mathcal H_n$ satisfies
\[
       I_{Ln+j}(\mathcal H_n)=I_j(M_n)\quad(j\ge 0).
\]
There is also a fixed smooth affine cubic over $\Z$, isomorphic
to affine space, with the same conclusion for a different $L$.
\end{theorem}

The substitution is performed after differentiating, while the
Hessian entries are linear or affine linear. We do not evaluate
a commutative cubic in a pair of noncommuting matrices. Even the
symmetry of the scalar Hessian has to be interpreted with care
after this operation.

\begin{theorem}[Arithmetic of attaining the bound]\label{thm:arithintro}
For the pencil and the two Hessians just described, there is an
effective sequence of sizes on which deciding attainment on
integer arguments is computably enumerable complete. At every
size in this sequence the attainment scheme is smooth over
$\Z$, with geometrically integral rational fibres. It has points
over both $\Z[1/2]$ and $\Z[1/3]$, and therefore over every field,
every $\Z_p$ and every finite residue ring $\Z/q\Z$.
\end{theorem}

\subsection*{How the proof works}
The first task is to build a coordinate system inside a free module
whose basis is unknown. A distinguished line and commuting shifts
will give a rectangular array. Relations between two coordinates
make its side lengths equal. Over an arbitrary ring the relations
also have to kill off-diagonal coefficients in a nilpotent ideal.
An equality test between two coordinates does both jobs.

The second task is to recover the input. Some further operators
become scalar tables on the array. A fixed finite list of identities
prescribes the tables for the addition and multiplication equations
of the input. Once the input scalars are known, every other entry
is forced. This uniqueness gives the inverse map from the product to the
space of pairs.

The third task is to remove the whole list of conditions. Two
nilpotents contain all the operators and their matrix units.
A block matrix with repeated equations has rank at most one
exactly on the desired scheme. Identity pivots turn this into
the linear pencil. Finally, three directed matrix units provide
a way of carrying a single copy of the pencil through a symmetric
second derivative, even modulo two.

\begin{center}
\small
\begin{tabular}{@{}p{.32\linewidth}p{.61\linewidth}@{}}
\toprule
Data allowed to vary & What stays fixed\\
\midrule
The affine scheme & The list of matrix relations and the encoding
of elementary equations\\[3pt]
The integer $n$ & Two coefficients, a unit constant and the rule $cn+1$\\[3pt]
The point of $S$ & The individual local conjugacy classes of the
two matrices at that size\\[3pt]
The base ring & Every identity of ideals and the two inverse maps
in \eqref{eq:product}\\
\bottomrule
\end{tabular}
\end{center}

\section[Comparisons]{What is fixed in related universality results}

\subsection{Singularities and entire parameter spaces}
Vakil's formulation of Murphy's law \cite{Vakil} asks for every
singularity type of finite type over $\Z$, where adjoining smooth
parameters is allowed. The incidence construction of Lee and Vakil
\cite{LeeVakil} makes it especially important to keep the scheme
structure of polynomial equations during an encoding. For
representation schemes, Millson and Kapovich \cite{Millson} obtain
a universality theorem for germs, using fundamental groups of
closed three-manifolds. Here one can read off germ statements from
\eqref{eq:product}, but one can also prescribe the components,
their intersections, and the global ring of functions on the
quotient all at once.

There are exact realization results for projective varieties in
the representation theory of finite-dimensional algebras.
Reineke \cite{Reineke} realizes every projective variety as a quiver
Grassmannian. Compare Hille \cite{Hille} for the moduli description
and Ringel \cite{Ringel,Wild} for extensions including the use of
a fixed wild acyclic quiver. Fixing the quiver still leaves the
ambient representation as an input. In our setting the two
endomorphisms might be regarded as a representation of a quiver
with one vertex and two loops. Neither of the endomorphisms is
prescribed. There is a single rule for selecting pairs in every
dimension, and there is no varying ambient representation or
chosen submodule.

The moduli construction of King \cite{King} uses a stability
condition. The relation between smoothness of representation
schemes and cyclic representations is discussed, for example,
by Galluzzi and Vaccarino \cite{Galluzzi}. A distinctive feature
of our construction is that the cyclic generator is replaced by
an intrinsic line. It can be reconstructed by a polynomial of
bounded degree in the pair, uniformly in the dimension. There is
no open cyclicity or stability test to apply after taking the
minors. The equations ensure cyclicity at every point.

\subsection{Completion, tensor sections and blow-ups}
Rank completion asks whether the unspecified entries in a partial
matrix can be supplied to achieve a rank bound. Algebraic methods
for completion are developed in \cite{KTT,BBS}. In a different
direction, Shitov \cite{ShitovTensor} relates tensor rank over
integral domains to the solution of polynomial equations. The
scheme-level distinction can be seen even for the equation
$u^2=0$. A test over fields that replaces it by $u=0$ gives the
same existence answer in every field, but misses its first-order
solutions over every field. We will keep such a square as an
equation, including through the reduction to minors.

For comparison, the integral completion constructions of
\cite{GanzCompletion} allow the pattern of the partial matrix
to change. The sections in \cite{GanzFive} allow the linear
section of a tensor border-rank locus to change, and
\cite{GanzTriples} fixes restrictions within a family of
triples while allowing the family to depend on the desired
equations. A linear size in the presentation can be valuable when
varying a section. Our fixed coefficients come at the cost of a
size exponential in the length of the description. The linear
bound here is on the bit length of the size.

A matrix obtained by tensoring coefficient matrices with variable
matrices also occurs in noncommutative rank. See
\cite{DMRank,DMInvariants,IQS} for ranks, semi-invariants and
algorithms, and \cite{DMSmall} for care needed over small fields.
For instance, homogenizing \eqref{eq:pencil} by replacing $I_n$
with a third argument $Z$ gives an element of a blow-up of the
span of the $M_i$. The usual maximum-rank problem there permits
all three arguments. We keep an invertible coordinate normalized
and study the lower end of the rank range on this affine space.
Dropping the normalization altogether would admit the zero
matrix in every size. In particular, our lower bound has no
implication that a maximum rank in a blow-up is $1$ modulo $n$.

\subsection{Recovering the equations from a dimension}
In the spectrum problem in finite model theory a fixed sentence
selects the cardinalities of its finite models. Jones and Selman
\cite{JS} relate these cardinalities to bounded computations.
See also the account in \cite{Durand}. The idea of indexing a
computation by tuples from a finite ordered set will be useful.
For a spectrum, existentially chosen orders or extra relations
may be harmless. For a scheme of solutions they can contribute
additional components, or infinitesimal choices. We obtain
everything from a distinguished origin and translations, including
the order used to read the description.

Klep and Tressl \cite{Tressl} study matrix rings model-theoretically.
Our use of matrix units has a different constraint. We must force
an array of growing size using a bounded number of equations in
a bounded number of letters. We do not name all the matrix units.
In particular we cannot introduce a new relation for each place
of a variable input. Section~\ref{sec:tables} explains how to
enforce a whole array of equations by one matrix identity.

\subsection{Generators and lengths}
Pairs generating integral matrix rings are studied in
\cite{Petrenko}. Kassabov \cite{Kassabov} gives a presentation of
$\Mat_m(\Z)$ by two generators and three relations. For generating
algebras over more general rings see \cite{First}. We want to
store a prescribed list of endomorphisms while keeping polynomial
access to the matrix units that separate them. The construction
in Section~\ref{sec:two} does this with one nilpotent shift and
one square-zero matrix, and makes their separate local types
constant.

Klep and \v Spenko \cite{Klep} show logarithmic word length for
generic tuples. Compare \cite{Jia} for a related exact-length
question, and \cite{ShitovLength,Sprung} for worst-case bounds
for arbitrary generating sets. Our assertion concerns words of
length \emph{at most} a bound. The pairs may satisfy many short
word identities, and the selected scheme can have no points
over a particular field. On this entire scheme, including all
infinitesimal points, the logarithmic bound follows by producing
the matrix units one at a time. We will use the two distinct
scales of an array index and an input-variable index to obtain
the shorter trace bound.

\section[One coordinate]{Forcing a nonzero origin in one coordinate}
\label{sec:axis}
In the next four sections we construct a fixed finite list of
relations in the free associative algebra over $\Z$. An equation
between block matrices abbreviates the equations between entries.
For an invertible letter we include a further letter and both
inverse relations. Likewise an invertible matrix of letters has a
matrix of formal inverse entries. Thus invertibility will produce
no parameters once the original operator is known. All exponents
in the relations are fixed. Powers depending on the size occur
only in proofs and for reading off coordinates.

\subsection{Relations on an axis}
On a module $W$ take an invertible $V$, an idempotent $B$ and
two invertibles $U_h$ for $h=2,3$. Impose
\begin{equation}\label{eq:U}
      U_h V U_h^{-1}=V^h,\qquad U_hB=BU_h=B .
\end{equation}
The numerical matrices used for the block index are
\[
      C_2=(-1),\qquad
      C_3=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
On $W^{\oplus(h-1)}$ introduce an invertible block operator $T_h$.
Write an ordinary letter for its diagonal repetition on this
module, with $C_h$ acting on the block index. Impose
\begin{equation}\label{eq:T}
      T_hB=BT_h=B,\qquad
      T_h V=\big(B+(1-B)C_h\big)V T_h .
\end{equation}
Thus $T_3$ requires four entries and four inverse entries. Over
$\Z$ one has $C_h^h=I$ and $I+C_h+\cdots+C_h^{h-1}=0$.
We will only need one of the two spectral tests at a time.

\begin{lemma}[The origin spans by translation]\label{lem:origin}
Over any field, for a finite-dimensional solution of
\eqref{eq:U}--\eqref{eq:T},
\[
              W=\sum_{a\ge 0} V^a\im B .
\]
In particular $B$ is nonzero if $W$ is nonzero.
\end{lemma}
\begin{proof}
We can extend the field to an algebraic closure. Write $\Lambda$
for the spectrum of $V$, a finite set of nonzero elements. For
each $h$, similarity in \eqref{eq:U} implies that raising to $h$
permutes $\Lambda$. This follows by triangularizing $V$ and
comparing the sets of diagonal entries. We need no assertion of
semisimplicity.

Take $h=2$ unless the characteristic is two, in which case take
$h=3$. Each eigenvalue $\zeta$ of $C_h$ satisfies
$\zeta^h=1$ and $\zeta\ne 1$. Consequently
\[
        \zeta\lambda\notin\Lambda\qquad(\lambda\in\Lambda).
\]
Indeed two distinct elements $\zeta\lambda,\lambda$ of $\Lambda$
would have the same $h$th power. This also establishes disjointness
when either spectrum of $V$ in the comparison is replaced by a
subset of $\Lambda$.

Put $W'=\sum_{a\ge 0}V^a\im B$. The space $W'$ is preserved by
$B$ and $V$, hence by $V^{-1}$ since $V$ is invertible and $W'$
is finite-dimensional. On the block repetition of $\im B$ the
map $T_h$ is the identity. Equation~\eqref{eq:T} then shows by
induction on $a$ that $T_h$ takes the block repetition of $W'$
into itself. Invertibility and finite dimension again give
invariance under the inverse.

On $W/W'$ the induced $B$ is zero. Write $\bar V$ for the induced
invertible matrix. The quotient of \eqref{eq:T} makes
$I_{h-1}\otimes\bar V$ similar to $C_h\otimes\bar V$. The former
has spectrum contained in $\Lambda$ and the latter has spectrum
disjoint from it. This is impossible unless $W/W'=0$. In this
argument $U_h$ need not descend to the quotient.
\end{proof}

\subsection{Why two exponents appear}
The power map and the block relation have complementary roles.
The first says that two possible spectral values cannot differ
by a nontrivial $h$th root of unity. The second forces just such
a collision on any quotient on which the origin disappears.
Using $-1$ alone would fail in characteristic two. Requiring a
primitive cube root as a scalar would introduce a choice of
coefficient field. The two by two integral block gives the
required shift of spectrum and makes no such choice.

There is already a model on a cyclic set of cardinality $t$,
provided $t\equiv 1\bmod 6$. On copies of a module $L$ indexed
by $a\in\{0,\ldots,t-1\}$ let $V$ shift by one cyclically, let
$B$ project to zero and let $U_h$ permute by multiplication by
$h$ modulo $t$. Use $T_h=C_h^a$ on the block index at position
$a$. For a step ending at a nonzero coordinate the recurrence in
\eqref{eq:T} multiplies by $C_h$. For the step ending at zero
it multiplies by the identity, which works since
$C_h^{t-1}=I$. The next section forces a common period without
having to specify $t$ in the relations.

\section[The grid]{A line and a forced grid}\label{sec:grid}

Take $d\ge 2$ copies of the preceding relations on the same
module $W$, putting a coordinate index $i$ on the letters. Demand
that all entries belonging to different coordinates commute,
including inverse entries. Set
\[
             P=B_1\cdots B_d.
\]
For each pair $i\ne j$ add one idempotent $D_{ij}=D_{ji}$ with
\begin{align}
 [D_{ij},V_iV_j]&=0,\qquad [D_{ij},V_l]=0\quad(l\ne i,j),
 \label{eq:D1}\\
 D_{ij}B_i=B_iD_{ij}&=D_{ij}B_j=B_jD_{ij}=B_iB_j .
 \label{eq:D2}
\end{align}
Here $[A,B]=AB-BA$. The projection $P$ will be the origin. We
call its image the root when it has rank one.

\begin{theorem}[Rigidity of the grid]\label{thm:grid}
On a positive finite-dimensional space over a field every solution
has $P\ne 0$. If $P$ has rank one, the dimension is $t^d$ for
an integer $t\equiv1\bmod 6$.

More generally, let $W$ be finite locally free of constant rank
$t^d$ over a ring $R$ and suppose $L=\im P$ is invertible. Put
$J_t=\{0,\ldots,t-1\}$. For $\alpha\in J_t^d$ let
$V^\alpha=\prod_i V_i^{\alpha_i}$. The canonical map
\begin{equation}\label{eq:grid}
 \Phi\colon\bigoplus_{\alpha\in J_t^d} L\longrightarrow W,\qquad
 (v_\alpha)\longmapsto\sum_{\alpha}V^\alpha v_\alpha
\end{equation}
is an isomorphism. If the base is nonempty, $t\equiv1\bmod 6$.
In these coordinates all the operators have the following
prescribed values.
\begin{itemize}
\item $V_i$ is translation by one and $U_{i,h}$ is multiplication
by $h$, both cyclically in coordinate $i$.
\item $B_i$ tests $\alpha_i=0$ and $D_{ij}$ tests
$\alpha_i=\alpha_j$, acting as the identity on the indicated
summands and as zero on the others.
\item $T_{i,h}$ acts on the block index at $\alpha$ by
$C_h^{\alpha_i}$.
\end{itemize}
Conversely these values give a solution for each such $t$ and $L$.
\end{theorem}

\subsection{Spanning and the return identity}
Work first over a field. On the image of a product of some of
the $B_i$, the remaining coordinate relations
\eqref{eq:U}--\eqref{eq:T} still hold. This uses commutation
of the inverse entries too. For $W_i=\im(B_1\cdots B_i)$ and
$W_0=W$, Lemma~\ref{lem:origin} gives
\[
                    W_{i-1}=\sum_{a\ge0} V_i^a W_i .
\]
Iterating yields the joint spanning statement
\begin{equation}\label{eq:span}
              W=\sum_{\alpha\in\N^d} V^\alpha \im P
\end{equation}
where $\N$ includes zero. In particular $\im P\ne0$ for $W\ne0$.

Now suppose that $v$ generates the one-dimensional image of $P$.
For any $a\in\Z$ there is a scalar $c_i(a)$ with
\[
                   B_i V_i^a v=c_i(a)v.
\]
Indeed the left side lies in the images of all the $B_l$ by
commutation for $l\ne i$. We have $c_i(0)=1$. For $j\ne i$,
using first $B_jv=v$ and then using $B_iv=v$ after a translation,
one obtains
\begin{align}
 D_{ij}V_i^a v
 &=B_iB_j V_i^a v=c_i(a)v ,\notag\\
 D_{ij}V_i^a v
 &=(V_iV_j)^a D_{ij}V_j^{-a}v
   =c_j(-a)(V_iV_j)^a v .
 \label{eq:return}
\end{align}
The two expressions are exact identities, valid also with a local
generator of an invertible root over a ring.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.84cm,y=.84cm,>=Stealth]
\foreach \i in {0,...,5}{
 \foreach \j in {0,...,5}{\fill[ink!30] (\i,\j) circle(1.5pt);}
 \fill[sea] (\i,\i) circle(2.6pt);
}
\draw[sea,thick] (0,0)--(5,5);
\draw[ink,->] (-.22,-.5)--(5.6,-.5) node[right]{$i$};
\draw[ink,->] (-.5,-.22)--(-.5,5.6) node[above]{$j$};
\draw[rust,thick,->] (.1,0)--(2.9,0);
\draw[rust,thick,->] (3,.1)--(3,2.9);
\draw[sea,thick,->] (.15,.15)--(2.85,2.85);
\fill[rust] (3,0) circle(2.5pt);
\node[anchor=east] at (-.65,0) {$v$};
\node[right] at (3,.35) {$V_i^a v$};
\node[right,fill=white,inner sep=1pt] at (3.3,3) {$(V_iV_j)^a v$};
\node[above left,sea,fill=white,inner sep=1pt] at (2,3.25) {$D_{ij}$};
\end{tikzpicture}
\caption{Two coordinates of the resulting grid, drawn before
wrap-around. Equation~\eqref{eq:return} puts the same vector
on the origin line and on its diagonal translate. Distinct
positions force both coefficients to be zero.}
\label{fig:grid}
\end{figure}

\subsection{A common period}
Each $i$ admits some $a>0$ with $c_i(a)\ne0$. For instance,
Cayley--Hamilton and invertibility express the identity as a
linear combination of strictly positive powers of $V_i$. Apply
this expression to $v$ and then apply $B_i$.

Over a field, if $c_i(a)\ne0$, both coefficients in
\eqref{eq:return} are nonzero and $(V_iV_j)^a v$ is in the root
line. Apply $1-B_i$ to it. Since $V_j^a$ commutes with $B_i$
and is invertible, $(1-B_i)V_i^a v=0$. Thus $V_i^a v$ belongs
to the root, and the same reasoning with $j$ gives $V_j^a v$
in the root. Conversely, a return of $V_i^a v$ to the root line
forces $c_i(a)\ne0$. The exponents of projective return form
a subgroup of $\Z$. The implications just proved show that all
coordinates have the same subgroup, say $t\Z$ with $t>0$.

As $U_{i,h}$ fixes $v$, equation~\eqref{eq:U} implies
\[
                    t\mid a\quad\Longleftrightarrow\quad t\mid ha.
\]
It follows that $t$ is prime to $6$. Write $V_i^t v=\lambda_i v$.
Conjugation by $U_{i,2}$ gives
$\lambda_i v=V_i^{2t}v=\lambda_i^2v$. Thus $\lambda_i=1$.
The period is an actual return, with no choice of a scalar
on crossing the last coordinate.

By \eqref{eq:span}, the $t^d$ vectors $V^\alpha v$ with
$\alpha\in J_t^d$ span. Commutation between distinct coordinates
gives
\begin{equation}\label{eq:delta}
 P V^{-\beta} V^\alpha v=
 \left(\prod_i c_i(\alpha_i-\beta_i)\right)v
 =\begin{cases}v&\alpha=\beta,\\0&\alpha\ne\beta.\end{cases}
\end{equation}
Thus they form a basis. Here $V^{-\beta}$ denotes the product
of the corresponding inverse powers. We obtain the dimension
and the asserted translations and zero tests.

\subsection{The last congruence and the other operators}
The formula for $U_{i,h}$ follows by commuting it through each
translation and using $U_{i,h}v=v$. To evaluate $D_{ij}$,
translate both indices down by $\alpha_j$ and use
\eqref{eq:D2} on the resulting vector with $j$th coordinate zero.
Translate back. This proves the asserted equality test without
assuming that $D_{ij}$ initially commutes with all the zero tests.

For each $T_{i,h}$ start with the block repetition of a vector
at coordinate $i=0$. Here $T_{i,h}$ is the identity. At steps
$1,\ldots,t-1$, \eqref{eq:T} multiplies the block index by
$C_h$ each time. At the last step, ending at zero, it does
not multiply by $C_h$. Consequently
\[
                         C_h^{t-1}=I .
\]
In every characteristic $C_3$ has order exactly three, since
$C_3^3=I$ and the lower left entry of $C_3$ is $1$. Hence
$t\equiv1\bmod 3$. Together with oddness this gives the asserted
congruence even in characteristics two and three.

\subsection{Removing infinitesimal freedom}
Let $R$ be local and let $v$ generate $\im P$. Since an idempotent
splitting commutes with base change, reduction modulo the maximal
ideal gives the same problem with a one-dimensional root. The
field argument gives the basis of \eqref{eq:grid} after reduction.
A square matrix invertible over the residue field is invertible
over the local ring, so \eqref{eq:grid} is an isomorphism already
over $R$. See also \cite[Tags 07RC and 00NV]{Stacks} for the
module facts used here.

For $a=t$ both coefficients in \eqref{eq:return} are units by
reduction. The same cancellation with $1-B_i$ as over the field
shows $V_i^t v=\lambda_i v$, with $\lambda_i$ a unit. Once again
$\lambda_i=\lambda_i^2$ gives $\lambda_i=1$. Now take $0<a<t$.
The right sides in \eqref{eq:return} are multiples of two
\emph{different basis vectors} in \eqref{eq:grid}. Equality
forces $c_i(a)=c_j(-a)=0$ in $R$. Reduction alone would only
put these elements in the maximal ideal. If $t=1$ the return
calculation suffices.

We now have the translations and zero tests exactly, including
\eqref{eq:delta}. The arguments for $U_{i,h},D_{ij},T_{i,h}$
use only equalities, hence work unchanged. All inverse entries
are forced by uniqueness of inverses. These conclusions are local
on the base, and the map \eqref{eq:grid} uses no generator of
the line in its definition. They therefore hold globally.
Conversely the cyclic model of Section~\ref{sec:axis} on every
coordinate, together with the stated equality tests, directly
satisfies \eqref{eq:D1}--\eqref{eq:D2} and all the relations.
This completes the proof of Theorem~\ref{thm:grid}.

\section[Scalar tables]{Scalar tables on a grid of lines}\label{sec:tables}

We now explain how to specify functions on $J_t^a$ by endomorphisms
of $W$ in a way that works over arbitrary rings. The number of
coordinates $d$ will eventually be chosen larger than all the
numbers of argument places occurring in a fixed finite collection
of formulas. For now we assume that enough coordinates are available.
We reserve the last one for forcing a diagonal form.

\subsection{Forcing a table by commutation}
For a set $A\subset\{1,\ldots,d-1\}$ of argument places, add a
letter $Q$ subject to the equations
\begin{equation}\label{eq:read}
 [Q,V_d]=[Q,B_d]=[Q,D_{id}]=0\quad(i<d),\qquad
 [Q,V_j]=0\quad(j\notin A).
\end{equation}

\begin{lemma}\label{lem:read}
In the grid coordinates, the possible $Q$ are precisely diagonal
operators given by functions $J_t^A\to R$ pulled back along the
coordinate projection. This correspondence commutes with change
of the ring.
\end{lemma}
\begin{proof}
All copies of the root line are identified in \eqref{eq:grid}.
Their endomorphism ring is canonically $R$, since the scalar map
$R\to\End_R(L)$ is an isomorphism locally. Thus a matrix of maps
between the copies has scalar entries, even if the line is not
free.

Shifting the zero projection in the last factor on the left and
right gives the units $V_d^a B_d V_d^{-b}$ for $a,b\in J_t$.
Commutation first with the diagonal units and then with the other
units forces a repeated matrix $Q'$ on the first $d-1$ coordinates,
with no entries changing the last coordinate. Restrict
$[Q,D_{id}]=0$ to the slice $\alpha_d=a$. It says that $Q'$
commutes with the indicator of $\alpha_i=a$. For two different
indices $\beta,\gamma\in J_t^{d-1}$ choose $i$ where they differ
and put $a=\beta_i$. The $(\beta,\gamma)$ entry of this commutator
is up to sign $Q'_{\beta,\gamma}$. Hence $Q'$ is diagonal.
Commuting with an unused shift now says exactly that the diagonal
is constant along that coordinate. The converse is immediate from
the description of the operators in Theorem~\ref{thm:grid}.
\end{proof}

We call such a letter a table on $A$. A table on the empty set is
a scalar operator. We can prescribe equality of two tables on a
subset by multiplying their difference by the diagonal indicator
of the subset. A Boolean table is required to square to itself.
For commuting idempotents we use the operations
\[
                 e\wedge f=ef,\qquad
                 \neg e=1-e,\qquad
                 e\vee f=e+f-ef .
\]
They preserve idempotents over any commutative ring. A general
ring may have many idempotents, so these equations alone do not
make a table an ordinary zero-one function. We will use them
with prescribed inputs and deterministic recurrences.

\subsection{Reading arguments, including repeated ones}
Suppose $Q$ has argument places $a_1,\ldots,a_l$. A formula
may require $Q$ on other variables, possibly with repetitions.
Take places $b_1,\ldots,b_l$ disjoint from the $a$'s, allowing
the $b$'s to coincide. Introduce a table $Q'$ on the set of the
$b$'s and require
\begin{equation}\label{eq:match}
           \left(\prod_{j=1}^l D_{a_j b_j}\right)(Q'-Q)=0.
\end{equation}
Each assignment to the $b$'s has an extension in which
$a_j=b_j$ in value for every $j$. The equation therefore fixes
$Q'$ at every assignment and has the intended solution.
Disjointness can always be arranged by a fresh copy on spare
coordinates followed by another use of this rule. Constants that
are single distinguished indices can be treated by requiring
the corresponding indicator and omitting that place from the
new table.

As an example, for argument places $1,2$ of $Q$, a read on the
diagonal at the place $3$ is specified by
\[
                    D_{13}D_{23}(Q'-Q)=0 .
\]
This imposes no restriction on the off-diagonal of $Q$. The
equations for the set of arguments of $Q'$ are essential here.
Without independence of places $1,2$, most of its entries would
remain unspecified.

\subsection{Order and bounded quantifiers}
The zero test is $B_i$ and the last-index test is
$V_i^{-1}B_iV_i$. If $Z$ is a Boolean table including the place
$i$, the table $H$ on the same places given by
\begin{align}
 B_i(H-Z)&=0,\notag\\
 (1-B_i)\bigl(H-(Z\vee (V_i H V_i^{-1}))\bigr)&=0
 \label{eq:prefix}
\end{align}
accumulates the disjunction from index zero through the current
index. Indeed, at coordinate $a>0$, conjugation of $H$ uses its
entry at $a-1$. After the initial value at zero, ordinary finite
induction uniquely specifies all entries. There is no condition
linking the last value back to the first.

Taking $Z=D_{ij}$ in \eqref{eq:prefix} gives the indicator of
$\alpha_j\le \alpha_i$. Conversely a final read of $H$ gives
the existential quantification of $Z$ in $i$. Namely, introduce
a table $H'$ with place $i$ omitted and set
\[
                 (V_i^{-1}B_iV_i)(H'-H)=0.
\]
Negation gives universal quantification. These rules and
\eqref{eq:match} give the following precise closure property.

\begin{proposition}\label{prop:formula}
Any fixed first-order formula on a finite order with equality
and named table predicates can be evaluated by a finite list of
table relations. For fixed predicates, every intermediate table
and the output table are unique. If the input entries are zero
or one, so are all entries produced, with their usual logical
values. The number of places required is bounded in terms of the
formula alone.
\end{proposition}
\begin{proof}
Use a distinct coordinate for each distinct variable in a version
of the formula with bound variables renamed. Use disjoint places
for the named tables and use \eqref{eq:match} for each occurrence.
Evaluate atomic order comparisons as above, use the displayed
Boolean polynomials for connectives, and eliminate one bound
variable at a time by \eqref{eq:prefix} and a final read.
Intermediate tables are indexed by the free variables of the
corresponding subformula. All operations used are unique in the
indicated order, including the auxiliary tables used to eliminate
a quantifier. This gives a finite choice of places independent of
$t$ and of the coefficient ring.
\end{proof}

\subsection{An example with a change of order}
For a fixed $p$, tuples in $J_t^p$ are indexed in lexicographic
order, the last coordinate changing fastest. Let $\mathrm{First}$
and $\mathrm{Last}$ denote the single-index endpoint tests, and
let $\mathrm{Next}(a,b)$ mean $a<b$ and no index is strictly
between them. The tuple successor test is the disjunction over
$j=1,\ldots,p$ of
\[
 \bigwedge_{i<j}(a_i=b_i)
 \ \wedge\ \mathrm{Next}(a_j,b_j)
 \ \wedge\ \bigwedge_{i>j}
 (\mathrm{Last}(a_i)\wedge \mathrm{First}(b_i)).
\]
The first and last tuples are specified coordinatewise. Thus a
fixed formula can address a tape or a time interval of length
$t^p$ by tuples. A recurrence along such an order has a genuine
initial position, even though the shifts that constructed it
were cyclic.

\section[Recovering a presentation]{Recovering a presentation from the size}
\label{sec:description}

\subsection{The input language}
Every affine scheme of finite presentation over $\Z$ has a
presentation with a finite explicit list of variables and equations
chosen among the forms
\begin{equation}\label{eq:gates}
 a=0,\qquad a=1,\qquad a=b,\qquad a+b=c,\qquad ab=c.
\end{equation}
Indeed, for each addition or multiplication in an expression
adjoin a variable equal to that operation. For a negative use
$a+b=z$ with $z=0$. Build integer constants from zero and one.
Eliminating an introduced variable uses the elementary ring
isomorphism $A[u]/(u-f)\simeq A$, valid with no reducedness
hypothesis. Thus this change of presentation is exact. The
variables in \eqref{eq:gates} need not be distinct.

Here is a particular choice of code to make the size and the
bounds unambiguous. A code $x$ starts with $1^v0$ for the number
of variables. These are indexed by $0,\ldots,v-1$. Use the
five successive three-bit strings from $000$ to $100$, in binary
order, as the tags of \eqref{eq:gates}, followed by the indicated
number of indices, each written $1^i0$. Use $101$ to end the
equation list and allow any number of trailing zero bits.
Reject unused tags, out-of-range indices, incomplete fields and
any other suffix. For a valid description write $S_x$ for its
scheme. Put
\begin{equation}\label{eq:t}
           t(x)=6\,\operatorname{value}_2(1x)+1 ,
\end{equation}
where the leading one is a delimiter. A change in the number of
trailing zero bits changes $t$ and leaves $S_x$ unchanged. If
$b$ is the length of $x$, then
\[
        6\,2^b+1\le t(x)<6\,2^{b+1}+1,\qquad v\le b<t(x).
\]
There is no circular choice of a number of coordinates in this
rule.

\subsection{The predicates to recover}
For $t>1$ with $t\equiv1\bmod 6$, write $(t-1)/6$ in binary and
remove its first bit to get a candidate code. Seven predicates on $J_t$ suffice to recover the presentation.
\begin{enumerate}
\item validity, with no arguments,
\item use of a variable index, with one argument,
\item five incidence predicates of arities $1,1,2,3,3$ specifying
the tuples occurring in equations of each type.
\end{enumerate}
Set the latter six predicates to false on an invalid input. The
following lemma justifies the use of a fixed finite set of
matrix relations for all these predicates. We give the details
because existential choices of a second solution of the auxiliary
relations would change the theorem.

\begin{lemma}[Deterministic tables]\label{lem:machine}
There is an integer $d$ and a finite list of integral polynomial
relations in the grid letters and table letters with the following
property for $t>1$. On the standard grid of side $t$, the seven
tables above and all the auxiliary letters have a unique solution,
with the prescribed entries on every coefficient ring.
\end{lemma}
\begin{proof}
Each predicate can be decided by a fixed deterministic machine
given a string of $t$ unary marks and, on separate tracks, a mark
at each queried index. In detail, count the marks into a binary
counter, subtract one, divide by six checking the remainder,
and parse the binary digits after the first one. The same scan
can count the queried indices in binary. Compare each index of
a parsed equation with $v$ and with its queried index. A bit
recording whether a match has occurred is used only after checking
all of the syntax. These operations require polynomial time
in $t$. For instance even a full scan of the marked input for
each parsed index and full sweeps of a polynomial-size work tape
for each digit operation have that bound. All the counters have
length $O(1+\log t)$. The case of an invalid input gives the
outputs specified above.

Use a one-sided tape with a fixed left endpoint convention, with
the finite tracks combined into a single cell alphabet. The head
and its state are recorded in the letter of the scanned cell.
We may require the machine to return to the first cell before
entering one of two absorbing states. There is a fixed $p$ such
that, for every $t\ge2$, the machine halts in fewer than
$t^p-1$ steps and never reaches the last of $t^p$ cells. Indeed
there are finitely many machines, their time and space bounds
are polynomial, and increasing $p$ absorbs every constant on
this range. The input takes only the first $t$ cells.

Use two $p$-tuples for time and cell, and extra arguments for
the queried indices. Introduce one Boolean table per possible
cell letter on these arguments. For every time, cell and query
require exactly one letter by the Boolean disjunction and
pairwise exclusions. At the first time the initial letter of
every cell is given by an order formula. Cells in the input
segment have first $p-1$ components zero. Their last component
is compared with each argument to set the respective track,
the initial head being at the first cell.

For every two consecutive times, the new letter of a cell is
a function of the three old letters at that cell and its two
neighbours. This is the usual local rule for a head moving at
most one cell at a step. Use fixed sentinel symbols outside the
two endpoints and prescribe an arbitrary fixed output on triples
that cannot appear in a legal run. Each output indicator is
a disjunction of the triples giving that output. Read a neighbour
by using a fresh tuple, the successor test and existential
quantification, with the sentinel supplied by the endpoint test.
Apply Proposition~\ref{prop:formula} to these fixed tests and
equate each next indicator with its value on the selected time
and cell tuples. Read acceptance in the first cell at the final
time.

For clarity, the quantifiers in this description range over
indices, never over possible tables. For a given collection of
letter tables, Proposition~\ref{prop:formula} uniquely evaluates
the right sides and the tests in all these identities. The
identities in turn force the letter tables, by induction on the
time tuple in its actual finite order. The initial entries are
zero or one in $R$ and the next entries are computed by the
Boolean polynomials. Thus no additional idempotent choices or
nilpotent perturbations occur. Conversely the prescribed runs
give a solution including all intermediate tables.

The procedures, the exponent $p$, and all formulas are now
fixed. Choose the number of coordinates large enough for the
argument places of all tables, all variables and all spare
places in the read operations, leaving one last coordinate
unused. Increasing it further changes none of the procedures.
\end{proof}

\subsection{The free table and the equations}
Enlarge $d$ once to include the finitely many further reads below.
Impose
\[
       B_1(V_1^{-1}B_1 V_1)=0,\qquad
       \text{validity table}=I .
\]
The first equation excludes $t=1$ on every nonempty base. The
second excludes every invalid presentation. Add one table $A$
with one argument place and no Boolean restriction, imposing
$(1-\mathrm{use})A=0$ on matched places. Thus its free entries
are exactly the $v$ scalars $a_0,\ldots,a_{v-1}$.
Read it on fresh places $i,j,k$ to obtain $A_i,A_j,A_k$, using
the subscripts here for the argument places. If $Q_+$ is the
addition predicate, impose
\[
                       Q_+(A_i+A_j-A_k)=0 .
\]
For multiplication use $Q_\times(A_i A_j-A_k)=0$, and for the
three other predicates use respectively $A_i$, $A_i-I$, and
$A_i-A_j$ as residuals. A repeated index in an equation simply
selects a tuple with two equal coordinates. All incidences are
evaluated, and for each equation the corresponding tuple occurs
on the grid. This enforces exactly the ideal of the given
presentation on the free scalars.

Collect all these equations, including the grid and inverse
relations, into one fixed list
\begin{equation}\label{eq:fixed}
 f_1(C_1,\ldots,C_q)=\cdots=f_l(C_1,\ldots,C_q)=0
\end{equation}
of noncommutative polynomials over $\Z$. Here $C_i$ now enumerate
the individual letters of the list, distinct from the two
numerical matrices in Section~\ref{sec:axis}, which will no longer be
needed. Include $C_1$ as an extra letter with $C_1=I$, for use
in the next section. Write $P(C)$ for the product of zero tests.

\begin{proposition}\label{prop:all}
On a nonempty base, a solution of \eqref{eq:fixed} on a vector
bundle $W$ of positive constant rank with $P(C)$ of rank one
requires $\rk W=t(x)^d$ for a valid code $x$. In that size the
data are equivalent to
\begin{enumerate}
\item a point of $S_x$ over the base,
\item an invertible sheaf $L$ and an isomorphism
$L^{\oplus t(x)^d}\simeq W$, taken up to isomorphism of $L$
compatible with the displayed map.
\end{enumerate}
This equivalence is functorial.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:grid} gives the line and the isomorphism. The
deterministic tables then have the values just proved, and the
free table gives the point. The code is uniquely determined by
the rank, so the same procedure works on every open set. In
the opposite direction use the specified matrices on copies
of the line with the given scalar entries, and transport the
solution through the isomorphism. On the resulting module the
copy at the origin is precisely the reconstructed line, with
all other copies recovered by translation. Hence both compositions
give the original data, and the formulas commute with pullback.
\end{proof}

\section[Two nilpotent generators]{Two nilpotents encode all the operators}
\label{sec:two}

We first make a general change of generators. It keeps track of a
distinguished polynomial $P(C)$, since simply repeating that
polynomial in several diagonal blocks would change its rank.
For the prescribed cutoff $b_0$ in Theorem~\ref{thm:main}, choose a fixed even integer
\[
                       m\ge \max(4,q+3,b_0^2+1).
\]
For ordinary $m$ by $m$ matrix units $e_{ab}$, the desired model
on $W^{\oplus m}$ is
\begin{equation}\label{eq:model}
 X=\sum_{a=1}^{m-1}e_{a+1,a}\otimes I_W,\qquad
 Y=e_{1m}\otimes I_W+\sum_{i=1}^{q}e_{2,i+2}\otimes C_i .
\end{equation}
The first matrix moves one step to the right in the diagram
below. The second sends the last position back to the first,
and positions $3$ through $q+2$ into the second.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.62cm,y=1.25cm,>=Stealth]
\foreach \i/\lab in {0/1,1/2,2/3,3/4,5/{q+2},6/m}{
  \node[draw=ink,rounded corners=1.5pt,minimum width=10mm,
    minimum height=7mm,text=ink] (a\i) at (\i,0){$\lab$};
}
\node (a4) at (4,0) {$\cdots$};
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/5}{
 \draw[->,thick,ink] (a\i)--(a\j);
}
\draw[->,dotted,thick,ink] (a5)--(a6);
\draw[->,thick,sea] (a6.north) to[out=125,in=55]
 node[above] {$I_W$} (a0.north);
\draw[->,thick,rust] (a2.south) to[out=245,in=300,looseness=1.05]
 node[below,inner sep=1pt] {$C_1$} (a1.south);
\draw[->,thick,rust] (a3.south) to[out=250,in=275,looseness=1.55]
 node[below,inner sep=1pt] {$C_2$} (a1.south);
\draw[->,thick,rust] (a5.south) to[out=250,in=255,looseness=1.26]
 node[below] {$C_q$} (a1.south);
\end{tikzpicture}
\caption{The forward shift $X$ and the nonzero blocks of $Y$.
The last column is reserved for the identity, so the return
through that column recovers a matrix unit without using any
of the unknown entries. Further shift positions may be inserted
before $m$.}
\end{figure}

The polynomials below recover the coordinates of this model.
\begin{align}
 E&=YX^{m-1}Y,\qquad
 E_{ab}=X^{a-1}EX^{m-b}\quad(1\le a,b\le m), \label{eq:units}\\
 \widehat C_i&=\sum_{a=1}^m E_{a2}Y E_{i+2,a}
       \quad(1\le i\le q). \label{eq:readC}
\end{align}
In \eqref{eq:model}, $X^{m-1}=e_{m1}\otimes I_W$. The first
row of $Y$ and the last column of $Y$ are the ones coming from
the single block $e_{1m}\otimes I_W$. Hence $E=e_{1m}\otimes I_W$,
$E_{ab}=e_{ab}\otimes I_W$ and $\widehat C_i=I_m\otimes C_i$.

We impose the relations
\begin{align}
 E_{ab}E_{cd}&=\delta_{bc}E_{ad},\qquad
       \sum_{a=1}^m E_{aa}=I,\label{eq:mx1}\\
 X&=\sum_{a=1}^{m-1}E_{a+1,a},\qquad
 Y=E_{1m}+\sum_{i=1}^q E_{2,i+2}\widehat C_i,\label{eq:mx2}\\
 [\widehat C_i,E_{ab}]&=0,\qquad f_j(\widehat C)=0 .
 \label{eq:mx3}
\end{align}
Take all indicated indices in range. Denote the list of residuals
by $g_1,\ldots,g_r$ and put
\[
                         P_*= E_{11}P(\widehat C).
\]
All these are polynomials in the two free letters with fixed
integral coefficients.

\begin{lemma}[Recovery on a direct summand]\label{lem:pair}
A solution of \eqref{eq:mx1}--\eqref{eq:mx3} on a vector bundle
$V$ is of the form \eqref{eq:model} on copies of $W=E_{11}V$,
canonically identified with $V$ by
\begin{equation}\label{eq:frame}
             (w_a)\longmapsto\sum_{a=1}^m E_{a1}w_a .
\end{equation}
The operators $C_i$ on $W$ satisfy \eqref{eq:fixed}. Conversely
\eqref{eq:model} gives a solution from any such list. In the
displayed coordinates $P_*$ is $P(C)$ on the first copy and zero
on every other copy.
\end{lemma}
\begin{proof}
The diagonal units give a direct sum and $E_{a1},E_{1a}$ identify
each summand with $W$. The inverse of \eqref{eq:frame} has
components $E_{1a}$. The commutators in \eqref{eq:mx3} force
$\widehat C_i$ to be diagonal with one common operator $C_i$ on
these copies. Restriction to the first copy gives the equations
for the $C_i$, with constants acting as multiples of the identity
of $W$. Equations~\eqref{eq:mx2} now give \eqref{eq:model}.
Conversely \eqref{eq:units}--\eqref{eq:readC} recover exactly
the desired units and repeated operators in the model, so all
the equations hold. Multiplication by $E_{11}$ gives the last
claim.
\end{proof}

\begin{corollary}\label{cor:types}
For any such solution on a nonempty base with $V$ of positive
constant rank $n$, one has $m\mid n$ and $W$ has rank $N=n/m$.
The separate local Jordan forms are those in
Theorem~\ref{thm:main}. Over every field $P_*\ne0$.
\end{corollary}
\begin{proof}
The rank assertion follows from \eqref{eq:frame}. The shift is a
sum of chains of length $m$ after trivializing $W$. All sources of
$Y$ have indices at least three, and its image is in the first
two copies, so $Y^2=0$. The blocks from $m$ and $3$ to $1$ and
$2$ are identities, the latter since $C_1=I$. For every
$i\ge 2$ replace a vector $w$ in copy $i+2$ by that vector minus
$C_iw$ in copy $3$. This invertible change fixes the first two
copies and kills the map from copy $i+2$. It gives two length-two
chains on copies of $W$ and $m-4$ zero copies. Finally
Lemma~\ref{lem:pair} and Theorem~\ref{thm:grid} give nonvanishing
on every nonzero field representation.
\end{proof}

The change of basis for the second matrix need not preserve the
first. In particular the two local Jordan assertions are separate,
and no claim of a fixed simultaneous Jordan form is involved.

\section[The projective frame]{The projective frame and descent}
\label{sec:descent}

For a fixed $n$, consider the functor of solutions of all the
$g_j$ on the trivial rank $n$ bundle for which the idempotent
$P_*$ has rank one. We first identify this functor without
discussing its expression in minors. In the next section we will
see that it is a closed subscheme of the full affine space of pairs.

\begin{proposition}\label{prop:descent}
Unless $n=mt(x)^d$ for a valid description $x$, there are no
such solutions on a nonempty base. Otherwise their functor is
represented equivariantly by $\PGL_n\times S_x$, with left
translation on $\PGL_n$.
\end{proposition}
\begin{proof}
The rank restriction follows from Corollary~\ref{cor:types} and
Proposition~\ref{prop:all}. At an admitted size, the map
\eqref{eq:frame} and the grid map \eqref{eq:grid} give a canonical
isomorphism on a base $T$
\begin{equation}\label{eq:projframe}
              L^{\oplus n}\ \xrightarrow{\ \sim\ }\ \cO_T^n ,
              \qquad L=\im P_* .
\end{equation}
We order the copies by $(a,\alpha)$ with $1\le a\le m$,
$\alpha\in J_t^d$. Locally trivializing $L$ gives an invertible
matrix. Changing this trivialization multiplies the matrix by a
unit. The corresponding point of the determinant open in
$\PP^{n^2-1}$ is well defined globally. This open, with the group
operation from matrix multiplication, is $\PGL_n$.

Conversely a point in this open gives local invertible matrices
which agree up to a scalar on overlaps. Indeed one can normalize
any chosen invertible projective entry to one on its coordinate
open. Given a point of $S_x(T)$, form the model matrices on the
trivial indexed module with the prescribed scalars. Conjugate by
the local matrices representing the projective point. Scalar
changes of representative cancel in conjugation, so the pairs
glue to endomorphisms of the trivial bundle on $T$.

Starting with a solution, the ordered copies of its line give
precisely the coordinates in which the model was proved unique.
Thus this conjugation returns the original pair. Starting with a
projective matrix, a local representative carries the unit vector
at $(1,\zz)$ to a generator of the recovered line. All translated
copies in \eqref{eq:projframe} are its corresponding columns, so
the original projective matrix and the prescribed point of $S_x$
are recovered. Both arguments are local identities of maps, hence
global and compatible with pullback. Conjugation on the left of
the pair multiplies the frame on the left as claimed.
\end{proof}

\subsection{A frame which does not lift globally}
Replacing $\PGL_n(R)$ by $\GL_n(R)/R^\times$ for all $R$ would
miss actual solutions. We spell out an example that occurs for
the single pencil. Let $R=\Z[\sqrt{-5}]$, $w=\sqrt{-5}$, and
$L=(2,1+w)$. One computes
\[
                 L^2=(4,2+2w,-4+2w)=(2)
\]
since the difference of the last two generators is $6$.
Consequently $L$ is invertible, with fractional inverse
$\tfrac12 L$. The quotient $R/L$ is $\FF_2$. If $L$ were
principal, generated by $a+bw$, its index would be
$a^2+5b^2=2$ by the determinant of multiplication, which is
impossible.

The map $R^2\to L$ given by the two generators splits because
$L$ is projective. Its kernel is an invertible module isomorphic
to $L^{-1}$ by taking determinants, and this is isomorphic to $L$.
Thus $L^{\oplus2}\simeq R^2$. For any size encoding
$S=\Spec\Z$, the even choice of $m$ yields $L^{\oplus n}\simeq
R^n$. Transport the model through such an isomorphism. Its
origin line is nonfree and therefore no single invertible matrix
over $R$ conjugates the standard model to this solution.

\subsection{Quotients over arbitrary bases}
The projection $\PGL_n\times S_x\to S_x$ is a trivial torsor for
left translation. It represents the orbit sheaf and is also a
categorical quotient in schemes. To see the latter assertion,
restrict an invariant map to the identity section. Translating
from that section reproduces the map on the whole product, and
the factorization is unique. This argument works after every
base change. In particular on invariant rings it gives
\begin{equation}\label{eq:invring}
 \Gamma(\PGL_{n,B}\times_B S_{x,B},\cO)^{\PGL_{n,B}}
                   \simeq B\otimes_\Z\Gamma(S_x,\cO).
\end{equation}
Invariance here means equality of the pullbacks along action
and projection. Over a finite field, invariance only under the
finite group of rational points is a different requirement.

The stabilizer in $\PGL_n$ is the trivial group scheme. The
stabilizer in $\GL_n$ is exactly the central $\Gm$. In particular
there are no extra infinitesimal stabilizers in small characteristic.
A direct description of the full generated algebra will follow
in Section~\ref{sec:words}.

\section[The determinantal ideal]{From equations to a single determinantal ideal}
\label{sec:minors}

Consider the fixed square matrix of free polynomials
\begin{equation}\label{eq:H}
                 H=\diag(P_*,g_1,g_1,\ldots,g_r,g_r).
\end{equation}
Write $H_n$ for its evaluation on the two generic $n$ by $n$
matrices, and $A_n=\Z[X_{ij},Y_{ij}]$ for their coordinate ring.
Here $P_*$ is evaluated as a polynomial on the whole space,
with no idempotence imposed in advance.

\begin{lemma}[The repeated residuals]\label{lem:res}
For every $n\ge1$, $I_1(H_n)=A_n$. Moreover, with $J$ the ideal
of all entries of the $g_j$ evaluated in size $n$,
\begin{equation}\label{eq:ideal2}
                    I_2(H_n)=J+I_2(P_*).
\end{equation}
Modulo this ideal $P_*$ is a rank-one idempotent.
\end{lemma}
\begin{proof}
Over a field, rank zero forces all the relations and also $P_*=0$,
contradicting Corollary~\ref{cor:types}. A proper ideal of entries
would have a residue field with just that property. This proves
the first claim.

At a field point with $\rk H_n\le1$, any one nonzero residual
would contribute rank at least two because of its two copies.
Thus all residuals vanish, and $P_*$ has rank one. Put
$A'=A_n/I_2(H_n)$. The images of the entries of $P_*$ generate
the unit ideal in $A'$, since otherwise they all vanish in some
residue field of $A'$. For each entry $u$ of any residual and
each entry $p$ of $P_*$, the product $pu$ is a minor of order
two up to sign, obtained using the two separate diagonal blocks.
It vanishes in $A'$. A linear combination expressing $1$ in
terms of the $p$'s now gives $u=0$ in $A'$. Hence $J\subset
I_2(H_n)$, with no passage to a radical. The opposite containment
in \eqref{eq:ideal2} follows by reducing $H_n$ modulo $J$.

Since all relations hold in $A'$, Lemma~\ref{lem:pair} shows
that $P_*$ is idempotent. Its split image is finite projective,
of rank one at every residue field. Conversely any such idempotent
has vanishing two-rowed minors, as one sees locally in a basis
adapted to its image and kernel.
\end{proof}

There are two different reasons for the block choices here.
The repetition is used over fields to exclude nonzero residuals.
The off-block minors then impose the entries of every residual
over rings. Merely knowing the fields on which the equations
vanish would not suffice for the latter step.

\subsection{A monic pencil invertible in small sizes}
\label{sec:monic}

We want a stronger normalization than a constant term independent
of $n$. The constant term will be the identity, and the whole
matrix will be invertible on commuting arguments. We can even
prescribe an initial interval of sizes in which no substitution
can make it singular. We modify the polynomial matrix before
linearizing. This changes neither of the two ideals in
Lemma~\ref{lem:res}.

Let $h=b_0^2+1\le m$. Form an alternating expression in $h$
slots $Z_1,\ldots,Z_h$, holding the coefficients $E_{ij}$ of
\eqref{eq:units} fixed. Its formula is
\begin{equation}\label{eq:alternator}
 T(Z)=\sum_{\sigma\in\mathfrak S_h}\operatorname{sgn}(\sigma)
 E_{11}Z_{\sigma(1)}
 \Bigl(\prod_{j=2}^h E_{j-1,j}Z_{\sigma(j)}\Bigr) E_{h1}.
\end{equation}
The product runs from left to right in increasing order.
Evaluate at $Z_j=E_{jj}$ and put
\[
        D_0=\sum_{a=1}^m E_{a1}T(E_{11},\ldots,E_{hh})E_{1a},
        \qquad u=I-D_0 .
\]
The following three facts explain the construction.
\begin{enumerate}
\item Modulo the relations, $T(E_{11},\ldots,E_{hh})=E_{11}$.
Indeed the multiplication rule kills every term except the
identity permutation, which gives the indicated matrix unit.
Thus $D_0=I$ and $u=0$ modulo the relations.
\item For any pair in size $n\le b_0$, $T$ vanishes. For the
chosen pair the coefficients are fixed, so $T$ is alternating
multilinear on a free module of rank $n^2<h$. Expansion on a
basis gives a repeated basis element in every term. Cancellation
of the two opposite signs is valid over every ring.
\item If $X,Y$ commute, then $E_{jj}=X^{m-1}E$ for all $j$.
These are equal arguments of $T$ and $h\ge2$, so again $D_0=0$.
\end{enumerate}
In particular $u=I$ in the last two situations, including at
the zero pair. In the first situation the identity is an identity
modulo the ideal of entries of the relations, since it was
deduced just by matrix multiplication using \eqref{eq:mx1}.

Replace $P_*$ and each $g_j$ by
\[
   P'=P_*+(I-P_*)u,\qquad
   g'_j=g_j+(I-g_j)u .
\]
Use the matrix
\begin{equation}\label{eq:Hprime}
 H'=\diag(P',u,u,g'_1,g'_1,\ldots,g'_r,g'_r).
\end{equation}
Its residuals $u,g'_1,\ldots,g'_r$ generate exactly the same
ideal of entries $J$ as before. One inclusion follows from
$u=0$ modulo $J$ and the other by subtracting the correction
terms. Also $P'=P_*$ modulo $J$. Thus the field argument and
the mixed-minor proof of Lemma~\ref{lem:res} give
\[
              I_1(H'_n)=(1),\qquad I_2(H'_n)=J+I_2(P_*).
\]
On every pair in the last two situations
$H'_n=I$ as an equality before imposing any ideal.

\subsection{Integral linearization}
We recall a form of Higman's linearization
\cite{Higman,AJ,AJMatrix}. We give the operations to keep track
of the fixed constant matrix and the exact order of the minors.
For a square polynomial matrix $H$ over $\Z\langle X,Y\rangle$
of size $a$, let $A$ contain its terms of degree zero and one.
For each monomial $\lambda L_1\cdots L_p$ of degree $p\ge2$
in entry $(i,j)$, take $p-1$ fresh indices, forming a directed
chain from external row $i$ to external column $j$. Put the
first edge $-\lambda L_1$ in a block $B$, the last edge $L_p$
in a block $C$, and the remaining edges $L_2,\ldots,L_{p-1}$
in a strictly upper triangular matrix $N$. There are no edges
between different chains. For example the term $\lambda XYX$
uses two internal indices with internal entry $Y$.

With $c$ internal indices set
\[
               M=\begin{pmatrix} A&B\\ C&I_c-N\end{pmatrix}.
\]
A dummy unit pivot can be included to make $c\ge1$. Every entry
is affine linear in $X,Y$, so this gives \eqref{eq:pencil}
after collecting the coefficients and evaluating. Strict upper
triangularity gives
\[
           (I_c-N)^{-1}=\sum_{i=0}^{c-1}N^i,\qquad
           A-B(I_c-N)^{-1}C=H .
\]
The latter identity follows by following each separate chain
once in its given order. It holds in the free associative algebra.
For $D=I_c-N$, multiplication first on the left by
$\left(\begin{smallmatrix}I&-BD^{-1}\\0&I\end{smallmatrix}\right)$
and then on the right by
$\left(\begin{smallmatrix}I&0\\-D^{-1}C&I\end{smallmatrix}\right)$
gives $\diag(H,D)$. Thus after evaluation in size $n$,
\begin{equation}\label{eq:linear}
                    M_n\ \sim\ \diag(H_n,I_{cn}).
\end{equation}
Here $\sim$ means left and right multiplication by invertible
matrices over the full coordinate ring. No localization is taken.

\begin{lemma}\label{lem:pivots}
If $T\sim\diag(I_a,T',0)$, where the zero part may be absent,
then $I_{a+j}(T)=I_j(T')$ for all $j\ge0$.
\end{lemma}
\begin{proof}
Invertible left and right multiplication preserves each ideal
by Cauchy--Binet applied in both directions. In the block matrix,
expanding any minor of order $a+j$ on the identity part leaves
minors of $T'$ of order at least $j$, which are in $I_j(T')$
by expansion. Adjoining all the identity rows and columns to
any $j$-minor gives the reverse inclusion.
\end{proof}

\subsection{Proof of the fixed pencil theorem}
Apply the linearization to $H'$ in \eqref{eq:Hprime}.
At the zero pair the linearized constant coefficient is an
invertible integral matrix by \eqref{eq:linear}. Multiply on
the left by its inverse, and use $M_n$ for this normalized
pencil. Thus $M_0=I_s$. The two consecutive
determinantal ideals of $M_n$ are, by Lemmas~\ref{lem:res}
and~\ref{lem:pivots},
\[
         I_{cn+1}(M_n)=(1),\qquad
         I_{cn+2}(M_n)=J+I_2(P_*).
\]
The latter defines precisely the functor of
Proposition~\ref{prop:descent}. This proves \eqref{eq:product}
and the empty-size assertion. All identities of ideals remain
identities on extension of scalars. No flatness is needed.
Equation~\eqref{eq:t} gives the bit bound since $m,d$ are fixed
and trailing zeros give arbitrarily many sizes. The local types
were proved in Corollary~\ref{cor:types}. Generation is proved
below in the stronger quantitative form.

By the properties of $H'$ the normalized pencil is invertible
on all commuting arguments and in every size through $b_0$.
Taking scalar indeterminates $a,b$ gives
\[
                \det(I_s+aM_1+bM_2)=1
\]
since the determinant is a unit of $\Z[a,b]$ with constant one.
Homogenizing shows that $aM_1+bM_2$ has characteristic polynomial
$\lambda^s$, hence $s$th power zero by Cayley--Hamilton.
Over any field a linear dependence between the two coefficients
would express the nonconstant part as a single tensor product
with a nilpotent first factor, making every evaluation invertible. But a size encoding $\Spec\Z$ has a solution of rank
$cn+1<sn$ over that field, since $s-c$ is the size of $H'$ and
$n>1$. This proves the plane assertion.

In the terminology of free loci \cite{KlepVolcic,HKV}, the pencil
has empty singular locus on each of the prescribed initial
levels. Even its full scalar two-dimensional family has constant
determinant. Nevertheless the deepest rank condition at the
universal lower bound has the product form at the later sizes.
Questions about large linear spaces of nilpotent matrices,
such as those in \cite{Pazzis}, concern a different extremum.
Here even a plane suffices. There can be no common strictly
upper triangular form for the
two coefficients over a field, since that too would make every
evaluation invertible.

Finally, in size $n>1$ over an algebraically closed field every
single matrix has a nonidentity stabilizer in $\PGL_n$. For a
nonscalar matrix $X$ use $X+\lambda I$, invertible for a choice
of $\lambda$ outside a finite set and still nonscalar. For a
scalar matrix use the whole group. This precludes a nonempty
equivariant product with the translation action. Size one
alone cannot give distinct nonempty schemes, for instance both
a point and an affine line over that field. This proves the
claimed optimality for the stated equivariant conclusion.

\section[Word and trace lengths]{Short matrix units and shorter trace generators}
\label{sec:words}

A word means a product of the two letters with no inverses,
allowing the empty word. We use the ordinary degree filtration
on their free associative algebra. The construction makes it
possible to exhibit a basis of the whole matrix algebra by
polynomials whose coefficients are integers independent of the
point, even when its projective frame does not lift.

\subsection{Reaching a specified coordinate}
For $a\ge0$ write $a$ in binary, most significant bit first,
using the empty string for zero. In coordinate $i$ use
$V_i^\epsilon U_{i,2}$ for a bit $\epsilon$. Apply the operators
for the bits in that order, with the first one on the right in
a product denoted $R_i(a)$. Every step changes the current
coordinate $z$ to $2z+\epsilon$ modulo $t$. Thus $R_i(a)$ is
a permutation on the grid and takes zero to $a$ for $a<t$.
Its inverse is given by the reversed list with the inverse
letters. In particular, reaching $a$ and returning from it both
cost at most twice its bit length in the original letters.

For a tuple $\alpha$ put
\[
                  R_\alpha=\prod_{i=1}^d R_i(\alpha_i) .
\]
All the original letters, including inverses, are available
as the fixed polynomials $\widehat C_i(X,Y)$ of
\eqref{eq:readC}. In the remainder of this section a hat on a
polynomial in the original letters denotes this substitution,
so that it acts on all $m$ copies of the grid. In particular
$\widehat{R_\alpha^{-1}}$ denotes a polynomial without inverse
operations in $X,Y$. There is a constant $c_0$ such that both
polynomials associated to $R_\alpha$ and $R_\alpha^{-1}$ have
degree at most
\begin{equation}\label{eq:length}
          c_0\sum_{i=1}^d (1+\log_2(1+\alpha_i)).
\end{equation}
The number of terms after expansion can be much larger than
this degree bound.

\begin{proposition}\label{prop:matrixunits}
For $u=(a,\alpha)$ and $v=(b,\beta)$ the polynomials
\begin{equation}\label{eq:polymatrix}
     F_{uv}=E_{a1}\widehat R_\alpha\,P_*\,
                        \widehat{R_\beta^{-1}}E_{1b}
\end{equation}
give a full set of matrix units at every point of $\cD_n$.
They have degrees bounded by $C\log n$ for one constant $C$.
\end{proposition}
\begin{proof}
In the recovered coordinates the rightmost unit takes copy $b$
to copy $1$ and kills all others. The following inverse permutation
takes precisely position $\beta$ to the origin. The projection
keeps this copy of the line and kills all others. The last two
steps take that line identically to position $(a,\alpha)$.
These are exactly the matrix units in any local trivialization
of the line. Their multiplication rules and the resulting
isomorphism
\[
             \Mat_n(R)\longrightarrow\End_R(R^n),
             \qquad e_{uv}\longmapsto F_{uv}(X,Y)
\]
hold globally since they hold locally. It is not necessary that
the isomorphism be conjugation by a global matrix.
The bound follows from \eqref{eq:length} and $n=mt^d$.
\end{proof}

It follows that the words through length $C\log n$ span at every
point, including the universal point over the coordinate ring.
This proves the generation assertion of Theorem~\ref{thm:main}.
There are $2^{l+1}-1$ words through length $l$, so over a field
spanning requires $2^{l+1}-1\ge n^2$. The order of growth is
therefore optimal whenever field points exist in unbounded size.

\subsection{Taking the trace of a single entry}
The invariant theory of several matrices under simultaneous
conjugation has different standard generators depending on
the characteristic. Compare the trace description of Procesi
\cite{Procesi} and the characteristic polynomial coefficients
in Donkin \cite{Donkin}. Restrictions to particular schemes can
have their own invariant theory, as for the commuting scheme
in \cite{Vaccarino,ProcesiCom}. We give direct lifts of generators
of \eqref{eq:invring}, without assuming that taking invariants
is exact for the ambient group action.

Choose the free table $A$ with argument place $i$. To read
the $j$th variable, $0\le j<v$, let $\alpha(j)$ have $j$ at
place $i$ and zero elsewhere. Then the identity of functions
on $\cD_n$ is
\begin{equation}\label{eq:trace}
 \tr\!\left(P_*\,\widehat{R_{\alpha(j)}^{-1}}\,\widehat A\,
                    \widehat R_{\alpha(j)}\right)=a_j .
\end{equation}
Indeed the conjugated table has diagonal value $a_j$ at the
origin, and $P_*$ selects exactly one copy there. Locally
the displayed matrix has one potentially nonzero diagonal
entry, equal to $a_j$. Taking the ordinary trace gives the
identity over any ring by localization. In particular there
is no division by the dimension of a block.

The degree on the left of \eqref{eq:trace} before taking trace
is $O(1+\log(1+j))$. The code has an explicit list of variables,
so $j<v\le b\le \log_2 t$. It follows that every generator
$a_j$ of the coordinate ring of $S_x$ is an integral linear
combination of traces of words of length
$O(1+\log\log n)$. Conversely all those traces are invariant.
Together with \eqref{eq:invring} this proves generation over
every base ring. In fact it proves surjectivity on invariants
of the restriction from the space of all pairs in these sizes,
since each trace extends to the ambient space.

To see sharpness, take the unpadded code for $v$ variables and
no equations. Then $b=v+4$, $S_x=\A^v$, and $\log_2 n=dv+O(1)$.
Over a field a polynomial ring of transcendence degree $v$
needs at least $v$ algebra generators. The words of length
through $l$ provide at most $2^{l+1}-1$ traces, so
$l\ge\log_2(v+1)-1$. This has order $\log\log n$. The same
sequence has field points everywhere, proving both lower
bounds in Theorem~\ref{thm:length}.

\subsection{Generators for the functions on the frame factor}
There is also an elementary description of how the matrix
entries distinguish the projective frames, as opposed to the
traces which discard them. In any size write $g$ for the
matrix of a projective frame on a chart. The entries of
$F_{uv}$ from \eqref{eq:polymatrix} are
\[
                 (F_{uv})_{ij}=g_{iu}(g^{-1})_{vj}.
\]
These products are invariant under rescaling the frame. They
generate the entire coordinate ring of $\PGL_n$ over $\Z$.
Indeed that ring is the degree-zero part of the homogeneous
localization $\Z[g_{iu},1/\det(g)]$, with each $g_{iu}$ of
degree one. A monomial of degree $n$ divided by $\det(g)$ is
the monomial times $\det(g^{-1})$. Expanding the latter
determinant allows each of the $n$ factors of the monomial
to be paired with an entry of $g^{-1}$. Any monomial of degree
$kn$ splits into $k$ such groups. This proves generation,
including over arbitrary bases.

Thus \eqref{eq:trace} and the entries of \eqref{eq:polymatrix}
recover functions on the two factors by different operations
on the same pair. The former need only reach a variable index.
The latter must reach an arbitrary position in the whole grid.
This accounts for the difference between the two logarithmic
scales.

\section[Local geometry]{Local geometry, lifts and finite rings}
\label{sec:local}

For the next statements fix a size admitting
$\cD_n\simeq\PGL_n\times S$. Put $D=n^2-1$.
The product provides information even at a point that lies on
several components and in residue characteristics dividing $n$.

\begin{proposition}\label{prop:completion}
For any $s\in S$ the completed local ring at the point $(1,s)$ is
\begin{equation}\label{eq:completion}
    \widehat{\cO}_{\cD_n,(1,s)}
       \simeq\widehat{\cO}_{S,s}[[z_1,\ldots,z_D]] .
\end{equation}
In particular all singularity types of schemes of finite type
over $\Z$ occur up to adjoining smooth parameters.
\end{proposition}
\begin{proof}
The projective chart at the identity normalizes $g_{11}=1$
and inverts the determinant. Subtracting the other entries of
the identity from the remaining coordinates identifies the
chart with an open of $\A^D$ containing the zero section. Its
local ring at $(1,s)$ is the localization of
$\cO_{S,s}[z_1,\ldots,z_D]$ at the ideal generated by the maximal
ideal and the $z_i$. Completion gives \eqref{eq:completion}, by
passing to the quotients by powers of this ideal. Any point of
a finite-type scheme over $\Z$ has an affine neighbourhood of
finite presentation, to which Theorem~\ref{thm:main} applies.
\end{proof}

\subsection{Lifts with a specified reduction}
Let $A'\twoheadrightarrow A$ be a surjection of local rings
with nilpotent kernel $J$, and fix $\xi=(g,s)\in\cD_n(A)$.
A unit entry of a representative of $g$ can be normalized to
one. Such a representative exists since line bundles over a
local ring are trivial. All lifts remain in this chart because
a lift of a unit is a unit. Consequently, for every lift of $s$
the choices of a lift of $g$ are parametrized, after choosing
one set of lifted entries, by the set $J^D$. The determinant
stays a unit. Thus the obstruction to lifting $\xi$ is exactly
that for $s$. The same reasoning over dual numbers gives for a
$K$-point over a field
\[
             \dim_K T_\xi(\cD_{n,K})
                 =D+\dim_K T_s(S_K).
\]
For the group summand the tangent vectors at the identity can
also be viewed as $\Mat_n(K)/KI_n$. Using trace-zero matrices
as a complement to the scalars would fail when the characteristic
divides $n$.

\begin{example}[Indistinguishable over fields]
Take $S=\Spec\Z[u]/(u^e)$ with $e\ge2$. The field points of
the resulting scheme form a single projective linear orbit
over every field. The rank locus nevertheless has a transverse
nilpotent coordinate of order exactly $e$. For a field $K$ the
point $u=z$ over $K[z]/(z^e)$ has no lift to $K[z]/(z^{e+1})$
since the $e$th power of any proposed lift is $z^e$ modulo $z^{e+1}$. The
frame variables cannot remove this obstruction. The trace
in \eqref{eq:trace} detects this coordinate, even though every
field-valued point evaluates it to zero.
\end{example}

\begin{example}[Mixed characteristic]
Take $S=\Spec(\Z/p^a\Z)$ for a prime $p$ and $a\ge1$. The entire
scheme in this size is $\PGL_n$ over $\Z/p^a\Z$. The rank bound
is attained over $\Z/p^a\Z$ in the sense of the minor equations,
but the same equations have no solution over $\Z/p^{a+1}\Z$.
Replacing the defining ideal by its radical would make the
whole family with $a\ge1$ indistinguishable.
\end{example}

\begin{example}[Disconnected bases]
Take $S=\Spec\Z[e,u]/(e^2-e,eu,(1-e)u^2)$.
An idempotent $e$ decomposes the base into two open and closed
pieces. On one of them $u$ vanishes, while on the other it has
square zero. For $R=K\times K[\varepsilon]/(\varepsilon^2)$ one
can take $e=(1,0)$ and $u=(0,\varepsilon)$. This solution gives
the same fixed grid size on both pieces. The incidence tables
are the same prescribed zero-one tables on the two pieces, even
though the \emph{free} table for the variables carries a
nontrivial idempotent and a nonzero nilpotent. Conversely every
solution over $R$ is obtained by taking the two solutions over the
factors and assembling them entrywise. No connectedness hypothesis
on the base was used to determine a code from the size.
\end{example}

\subsection{Counting all frames}
If $R$ is a finite local ring with residue field $\FF_q$ and
maximal ideal $\mathfrak m$, the product gives
\begin{equation}\label{eq:count}
 \#\cD_n(R)=\#S(R)\,|\mathfrak m|^D
                 \frac{\prod_{i=0}^{n-1}(q^n-q^i)}{q-1}.
\end{equation}
Indeed, every invertible matrix modulo $\mathfrak m$ has
$|\mathfrak m|^{n^2}$ lifts, all invertible. The order of
$\GL_n(\FF_q)$ counts ordered bases and $|R^\times|$ is
$(q-1)|\mathfrak m|$. Quotienting by scalar units is valid
here because $R$ is local. For a finite product of local rings
the counts multiply, as the point functor preserves finite
products of rings. This formula counts solutions of the minor
equations over rings, without requiring a separate convention
for matrix rank over a ring.

\section[Arithmetic]{Arithmetic of a fixed rank bound}\label{sec:arithmetic}

Here attainment over a ring means a point of $\cD_n$ on that
ring. Over $\Z$ it is equivalent to asking whether a pair of
integer matrices has rational rank exactly $cn+1$ in the pencil.
Indeed vanishing of integral minors can be tested in $\Q$, and
the unit ideal in the preceding order supplies the lower bound.
The latter condition also guarantees rank $cn+1$ in every residue
field for a given integral solution.

\subsection{A general equivalence}
Fix a nonzero ring $R$ and consider polynomial systems with
integer coefficients interpreted in $R$. There are effective
reductions in both directions between solvability of these systems
and the set of sizes $n$ with $\cD_n(R)\ne\varnothing$. In one
direction use \eqref{eq:gates}, the code and $n=mt(x)^d$. A
point of $S_x$ supplies a solution using the identity projective
frame, and projection recovers a point of $S_x$ from any solution.
In the other direction one may simply use the minors, but there
is a shorter description.

Indeed from a binary size $n$ test divisibility by $m$, take
an exact integer $d$th root of the quotient if it exists,
and use \eqref{eq:t} to recover the description. Output $1=0$
in invalid cases. Each of these operations can be done in time
polynomial in the bit length of $n$ by ordinary integer arithmetic
and binary search for the root. The recovered list has length
$O(1+\log n)$. Conversely construction of the binary size takes
polynomial time in the length of the explicit list. These are
bounds on conversions between descriptions. They do not give
bounds on the cost of finding a point. For example, with
$R=\Q$ this yields an equivalence with rational solvability,
without presupposing an answer to Hilbert's tenth problem over
$\Q$. Compare Poonen \cite{PoonenQ} for reductions involving
rational points on smooth projective varieties.

\subsection{Smooth examples with two local sections}
The Davis--Putnam--Robinson--Matiyasevich theorem
\cite{Matiyasevich} gives a polynomial $P(e,x)$ with integer
coefficients, where $x$ is a fixed finite tuple, for which
\[
            \{e\in\N\mid\ \exists x\in\Z^l,\ P(e,x)=0\}
\]
is computably enumerable complete. We use $l$ here for the
length of $x$. Nonnegative existential variables can be replaced
by sums of four integer squares. Poonen \cite{PoonenZ} obtains
undecidability under a smoothness condition on projective
closures over $\Q$. For our application we need a relative
condition over $\Z$ and uniform local sections.

Over $\A^1_\Z$ with coordinate $e$ use extra variables $y,z,a,b$
and set
\begin{align}
 W&=(2y-1)(3z-1)P(e,x),\notag\\
 \mathcal S\colon\qquad a(a+1)+b^2+W^2&=0. \label{eq:arith}
\end{align}
Write $S_e$ for the base change of this scheme to the integral
value $e$. For integer arguments $a(a+1)\ge0$, and neither
$2y-1$ nor $3z-1$ can vanish. Hence an integer point forces
$P(e,x)=0$, and any such zero gives a point with $a=b=y=z=0$.
On $D(2)$ use $y=1/2$ and on $D(3)$ use $z=1/3$, with all other
unknowns set to zero. These are sections over the parameter
line on the indicated opens. We require no agreement between
the two sections on their overlap.

\begin{lemma}\label{lem:smooth}
The scheme $\mathcal S$ is smooth over the parameter line. Its
fibre over every point of that line is geometrically integral
and rational over the residue field.
\end{lemma}
\begin{proof}
The relative derivatives in $a,b$ are $2a+1,2b$. In characteristic
two the former is a unit. In other characteristics simultaneous
vanishing gives $a=-1/2$, $b=0$ and $W^2=1/4$. Then the derivative
in $y$ is $4W(3z-1)P(e,x)\ne0$ since all the factors of $W$
are nonzero. This proves relative smoothness by the hypersurface
Jacobian criterion \cite[Tag 01V4]{Stacks}.

Fix a field and a parameter value. In characteristic two the
change $v=a+b$ turns the equation into $v^2+a+W^2=0$, allowing
$a$ to be eliminated. The fibre is affine space. In odd
characteristic suppose first that $P(e,x)$ is a nonzero
polynomial. On the open where $Q=(3z-1)P(e,x)$ is invertible,
one can replace $y$ by $W$ as a coordinate. This identifies that
open with the product of the principal open in $(x,z)$ and the
affine quadric
\[
                       a(a+1)+b^2+W^2=0 .
\]
Its homogenization has rank four, so cannot factor even
geometrically. Projection from the origin proves rationality. On
$a\ne0$, with $v=b/a$ and $w=W/a$, one obtains
$a=-1/(1+v^2+w^2)$. The full coordinate ring injects into its
localization at $Q$, since it is free of rank two over the
polynomial ring in $x,y,z,b$ by monicity in $a$. This argument
persists after field extension. It proves geometric integrality
and the claimed density of the rational open, including when the
characteristic is three.

If $P(e,x)$ is identically zero, the equation reduces to an
affine conic times an affine space. Its homogenization has rank
three and the same parametrization with $w$ omitted proves
rationality. This covers every fibre.
\end{proof}

Apply the fixed presentation rule to $S_e$ with $e$ written as
an integer constant. The sizes can be made strictly increasing
by appending zero bits as necessary. At each such size, the
product with $\PGL_n$ preserves smoothness, geometric integrality
and rationality of the fibres, since the group is the determinant
open of projective space. The identity section of the group
lifts each specified local section. Every field and every
$\Z_p$ receives a map from at least one of the two localizations,
and the Chinese remainder theorem combines the prime-power
solutions modulo any positive integer. Integral attainment is
equivalent to membership in the chosen complete set. It is
itself computably enumerable by listing possible integer entries
and checking the equations. This proves the pencil part of
Theorem~\ref{thm:arithintro}.

\section[The full Hessian]{A pencil inside the full Hessian of a cubic}
\label{sec:hess}

The ordinary Hessian of a cubic is a symmetric matrix of linear
forms. The classical Hessian hypersurface uses its determinant at
scalar arguments, as in \cite{Ciliberto,Gondim}. We instead take
the entire matrix of second partial derivatives, evaluate each
linear entry at matrix arguments and impose minors on the resulting
block matrix. It matters that the linear entries are evaluated
\emph{after} ordinary differentiation. The argument below works
for an arbitrary square integral pencil, even if its coefficients
have no symmetry.

\subsection{The cubic and the substitution}
For this section let $M_n=\sum_{i=0}^r M_i\otimes X_i$ where
$X_0=I_n$, $M_i\in\Mat_s(\Z)$ and the other $X_i$ are free.
We will take $r=2$ for the application. Use $h=r+4$ scalar
coordinates $z$ with labels
\[
                    *,0,1,\ldots,r,\diamond,\triangle .
\]
For the remaining coordinates take columns $a,b$ of length
$2s$, a variable $y_i$ for every label, and $w_{ij}$ for every
unordered pair of distinct labels, using the displayed order.
Write $u=(a,b,y,w)$. Form
\begin{align}
 D(z)&=\begin{pmatrix}
  0 & \sum_{i=0}^r M_i(z_i-z_*)\\
  (z_\diamond-z_*)I_s & z_* I_s
 \end{pmatrix},\label{eq:Dpencil}\\
 F_G&=a^{\mathsf T}D(z)b+\sum_i z_i^2y_i+
                \sum_{i<j} z_i z_j w_{ij}+G(u),\label{eq:cubic}
\end{align}
where $G$ is any homogeneous cubic in $u$. The projective
$(h-1)$-plane $u=0$ lies on the hypersurface. On this plane
the $y_i$ derivatives are $z_i^2$, so every point is in the
relative smooth locus over $\Z$.

Let $e_{ij}$ now denote the three by three matrix units indexed
by $0,1,2$. Write $I=I_{3n}$. Set all the matrix arguments
corresponding to $u$ equal to zero, and prescribe
\begin{align}
 Z_*&=I,\qquad Z_i=I+e_{01}\otimes X_i\quad(0\le i\le r),
 \label{eq:hesssub}\\
 Z_\diamond&=I+e_{12}\otimes I_n,\qquad
 Z_\triangle=I+e_{20}\otimes I_n .\notag
\end{align}
All the $Z$'s are unipotent with square-zero difference from
the identity. Only $r$ coordinates vary. Denote the resulting
full Hessian by $\mathcal H_n$. It is independent of $G$ since
all second partials of $G$ are linear in $u$.

\begin{theorem}[Integral Hessian identity]\label{thm:hess}
Over the polynomial ring over $\Z$ on all entries of the
arguments, there are invertible row and column operations giving
\begin{equation}\label{eq:hequiv}
      \mathcal H_n\ \sim\
                \diag\bigl(I_{(6s+6h)n},M_n,0\bigr).
\end{equation}
Consequently for all $j\ge0$,
$I_{(6s+6h)n+j}(\mathcal H_n)=I_j(M_n)$.
\end{theorem}

\subsection{Extracting exactly one copy}
In the coordinates $(a,b)$ the only nonzero Hessian blocks are
$D(z)$ and its scalar transpose $D(z)^{\mathsf T}$. Their mixed
derivatives with all the remaining coordinates vanish at $u=0$.
Permuting the two column groups separates the two blocks.
Write
\[
 B=\sum_{i=0}^r M_i\otimes e_{01}\otimes X_i,\qquad
 C= I_s\otimes e_{12}\otimes I_n .
\]
The first evaluated block is
$\left(\begin{smallmatrix}0&B\\ C&I_{3sn}\end{smallmatrix}\right)$.
Eliminating the identity pivot leaves $-BC$. Since
$e_{01}e_{12}=e_{02}$, the only surviving row and column layers
give $-M_n$ up to permutations, with all other entries zero.

For the second block the transpose acts on the scalar coefficient
indices before substitution. The upper right block is now $C$
and the lower left one is
$\sum_i M_i^{\mathsf T}\otimes e_{01}\otimes X_i$.
The reverse product vanishes because $e_{12}e_{01}=0$.
Thus the two blocks together contribute $6sn$ identity pivots
and one copy of the pencil, with a sign removed by an invertible
row operation. Transposing the fully evaluated first block would
instead transpose the little matrix units as well, giving a
different computation.

\subsection{The remaining rectangular blocks}
The $z,z$ block vanishes at $u=0$ and so does the block within
$(y,w)$. In the rows $(y,w)$ and columns $z$, the rectangular
matrix $Q$ acts on a tuple of length-$3n$ columns $v_i$ by
\begin{equation}\label{eq:rect}
       (2Z_i v_i)_i,\qquad (Z_j v_i+Z_i v_j)_{i<j}.
\end{equation}
The rows for pairs containing $*$ have identity coefficients
on $v_i$ for $i\ne *$. Eliminate these variables in the remaining
rows by setting $v_i=-Z_i v_*$. This is block elimination on
unit pivots, giving $3n(h-1)$ identity pivots. The star square
retains the row $2v_*$. Every other pair now contributes
\[
                       -(Z_jZ_i+Z_iZ_j)v_* .
\]
Add $Z_i Z_j$ times the star square row to obtain
$[Z_i,Z_j]v_*$. All such row operations are invertible and
require no division by two. Reversing an ordered pair merely
changes the sign of the resulting commutator.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,x=1.15cm,y=1cm]
\node[circle,draw=ink,thick,minimum size=8mm] (a) at (0,2) {$0$};
\node[circle,draw=ink,thick,minimum size=8mm] (b) at (-1.8,-.4) {$1$};
\node[circle,draw=ink,thick,minimum size=8mm] (c) at (1.8,-.4) {$2$};
\draw[->,very thick,sea] (b) -- node[left=3pt] {$e_{01}$} (a);
\draw[->,very thick,sea] (c) -- node[below=3pt] {$e_{12}$} (b);
\draw[->,very thick,sea] (a) -- node[right=3pt] {$e_{20}$} (c);
\node[anchor=west,align=left,text=ink] at (3,.75)
{$e_{01}e_{12}=e_{02}$\\[4pt]$e_{12}e_{20}=e_{10}$\\[4pt]$e_{20}e_{01}=e_{21}$};
\end{tikzpicture}
\caption{Arrows act on columns. Every two-step product has a
different source and a different target. All three reverse
products vanish. This supplies pivots for both orientations
of the rectangular block.}
\label{fig:triangle}
\end{figure}

Take the three ordered pairs
$(0,\diamond),(\diamond,\triangle),(\triangle,0)$. As
$X_0=I_n$, the commutators are respectively
\[
       e_{02}\otimes I_n,\qquad e_{10}\otimes I_n,\qquad
       e_{21}\otimes I_n .
\]
The nonzero rows in the stacked matrix are a permutation of
$I_{3n}$. Hence we can pivot all the remaining columns and
clear the other rows by elementary operations. The total
contribution of $Q$ is $3nh$ unit pivots and zeros.

The other rectangular block $Q'$ has the transpose pattern of
the scalar pencil, retaining each $Z_i$ untransposed. To reduce
it, take its ordinary transpose \emph{after} evaluation. This
is exactly \eqref{eq:rect} with all $Z_i$ replaced by
$Z_i^{\mathsf T}$. The three commutators are now negatives of
the transposes of the displayed units. Their nonzero rows are
again the rows of an identity up to signs and permutation.
Transposing the reduction back gives $3nh$ more identity pivots.
A column permutation separates $Q$ and $Q'$. Counting all
pivots proves \eqref{eq:hequiv}, and Lemma~\ref{lem:pivots}
gives the ideal identities.

\subsection{The role of the third direction}
Suppose one omits the coordinate $\triangle$ and uses only the
directions $e_{01}$ and $e_{12}$ in this substitution. Over a
field of characteristic two the square rows in \eqref{eq:rect}
vanish. After the first eliminations the remaining pair rows
are commutators, all supported on $e_{02}$, since products
of two copies of $e_{01}$ vanish. They detect at most one of
the three column layers of $v_*$. Thus this shortened version
does not have all the asserted unit pivots. Closing the directed
triangle gives the two missing layers and, independently,
those needed in the transpose calculation. The proof applies
even when $2$ is nonzero and is a zero divisor.

\section[Choosing smooth cubics]{Choosing the cubic and its smooth locus}
\label{sec:smoothcubic}

\begin{proposition}\label{prop:smoothcubic}
For the fixed $D(z)$ in \eqref{eq:Dpencil}, the space of cubics
$G(u)$ in \eqref{eq:cubic} has a nonempty open of projectively
smooth choices over the algebraic closure of every field.
There exists a single $G$ with integral coefficients for which
$F_G$ is projectively smooth over $\Q$ and over the complement
of finitely many primes. Its smoothness along $u=0$ holds over
all of $\Z$.
\end{proposition}
\begin{proof}
Work over an algebraically closed field. Let $\ell$ be the
number of $u$ variables and $g$ the dimension of the affine
space parametrizing $G$. At $u=0$ the square derivatives
already prove the claim along the marked plane. Off the plane,
first consider the projective locus on which the $h$ derivatives
in $z$ vanish. These derivatives are independent of $G$. We
claim its dimension is at most $\ell-1$.

At $z=0$ this bound holds in the ambient projective space.
On the part $z\ne0$ normalize one $z$ coordinate to one. The
linear part of the $h$ derivatives in the variables $(y,w)$
is given by the gradients at $z$ of all the quadratic monomials
in $z$. In characteristic different from two, they span the
whole covector space. Indeed the square at the unit coordinate
gives that coordinate covector, and each pair with the unit
coordinate gives the other covector modulo it. Hence the
derivative equations impose $h$ independent conditions in
$(y,w)$, giving dimension at most $h-1+\ell-h=\ell-1$.

In characteristic two the paired gradients span exactly the
annihilator of $z$. They all annihilate it and the $h-1$ pairs
involving the unit coordinate are independent. The affine system
for $(y,w)$ therefore has rank $h-1$ and is consistent precisely
when
\[
                         a^{\mathsf T} D(z)b=0 .
\]
This follows by contracting the remaining derivatives in $z$
with $z$ and using the linearity of $D$. Over $D(z)\ne0$
the displayed polynomial is nonzero in $(a,b)$ and imposes
one more condition. Over $D(z)=0$ there is at least one extra
condition on $z$, since the lower right block of $D(z)$ is
$z_* I_s$. In either part the dimension is again at most
$\ell-1$.

At each point off $u=0$ normalize a nonzero $u$ coordinate
$u_j$ to one. For singularity, in addition to the $z$
derivatives one needs the value and the derivatives in the
other $\ell-1$ coordinates of $u$ to vanish in this affine
chart. Varying the coefficients of $u_j^3$ and $u_j^2u_i$
for $i\ne j$ adds an arbitrary affine linear function in
those coordinates. Hence the value and the $\ell-1$ derivatives
impose $\ell$ independent affine conditions on $G$, also in
characteristic three. The singular incidence has dimension
at most $(\ell-1)+(g-\ell)=g-1$. Its projection is closed by
properness of projective space, and cannot fill the parameter
space.

The resulting nonempty open over $\Q$ contains an integral
tuple since the integer lattice is Zariski dense in affine
space over $\Q$. For this integral choice the projective
singular incidence has closed image in $\Spec\Z$ missing the
generic point, hence supported at finitely many primes. The
calculation on the marked plane is unchanged by the choice.
\end{proof}

The argument over each algebraic closure does not assert that
one can choose a single integral tuple giving everywhere smooth
projective reduction. The Hessian identity never uses smoothness
off the plane. This distinction allows it to hold over the full
integer base. A different realization of prescribed parameter
schemes by varying smooth hypersurfaces is given in
\cite{GanzPlanes}, where the points parametrize linear spaces
on the hypersurface. The points here parametrize matrix arguments
in a fixed substitution.

\subsection{An everywhere smooth affine choice}
Take $G=0$ and put $z_*=1$ in $F_0$ before differentiating.
The affine equation solves for $y_*$ with coefficient one,
since no other term involves $y_*$. The resulting hypersurface
is isomorphic to affine space over $\Z$. The Hessian in this
embedding is obtained by deleting the $z_*$ row and column
and setting $z_*=1$ in the remaining entries. Substitute as
in \eqref{eq:hesssub}, sending a scalar constant to that multiple
of $I_{3n}$.

The blocks on $(a,b)$ still give $6sn$ pivots and one copy
of $M_n$. In the rectangular part the rows for pairs with $*$
now supply identity blocks on all remaining $z$ columns, and
the other orientation has the corresponding column pivots.
There are no star columns left to eliminate. Thus the affine
Hessian is equivalent to
\[
                  \diag(I_{(6s+6(h-1))n},M_n,0).
\]
This computes the Hessian of the specified defining equation in
its affine coordinates. No invariance under nonlinear changes
of coordinates on affine space is implied.

\subsection{The two rank laws}
Use the monic pencil of Theorem~\ref{thm:main} and $r=2$ in
these constructions. With $L=6s+6h$ in the homogeneous case
and $L=6s+6(h-1)$ in the affine case, we have
\begin{align*}
 I_{(L+c)n+1}(\mathcal H_n)&=(1),\\
 I_{(L+c)n+2}(\mathcal H_n)&=I_{cn+2}(M_n).
\end{align*}
This proves Theorem~\ref{thm:hintro}. Since the argument space
is the same space of pairs down to equality of defining ideals,
the trace assertions, the local rings and the arithmetic family
of Section~\ref{sec:arithmetic} apply without changing a size.
In particular this proves the remaining assertions of
Theorem~\ref{thm:arithintro}.

\section[Plane cubics]{A second realization using plane cubics}
\label{sec:plane}

The previous substitution places each variable in one off-diagonal
block of one coordinate. If instead a whole pencil may be used
in a single coordinate, the number of scalar variables can be
reduced to three. The following construction also illustrates
how a repeated block can preserve an exact determinantal ideal,
including torsion, when the smaller minors generate the unit
ideal.

\subsection{Two smooth models}
For a scalar $d$ consider the homogeneous plane cubic
\begin{equation}\label{eq:plane}
                    f_d=xyz+xz^2+dx^3+y^3.
\end{equation}
It is projectively smooth over the open where $d(432d-1)$
is invertible. To check this, work in a geometric fibre.
At $x=0$ the only point is $[0:0:1]$, where the $x$ derivative
is one. On $x=1$ the equation becomes
$yz+z^2+d+y^3=0$. At a singular point
\[
                   y=-2z,\qquad z+12z^2=0 .
\]
If $z=0$, the equation forces $d=0$. Otherwise $12$ must be
invertible and $z=-1/12$, $y=1/6$. Substitution forces
$d=1/432$. This proves smoothness on the stated open, also
in characteristics two and three.

Thus $d=1$ and $d=-1$ give smooth projective cubics over
$D(431)$ and $D(433)$ respectively. These principal opens cover
$\Spec\Z$ since $431$ and $433$ are coprime. A single smooth
model is also available after extending the base. Take $d$ a
root of $d^2-432d+1=0$. The discriminant $432^2-4$ lies strictly
between $431^2$ and $432^2$, so this defines a real quadratic
field. In its ring of integers both $d$ and $432d-1=d^2$ are
units.

\subsection{Identical evaluated Hessians}
In the ordinary Hessian of \eqref{eq:plane}, use the substitution
$(x,y,z)=(0,0,M_n)$, where the matrices have size $sn$. This
uses the line of the affine cone over $[0:0:1]$. It requires
no assumption that $M_n$ be invertible as a projective
coordinate. The result is the same for all $d$. Direct differentiation gives
\[
 \mathcal K_n=
 \begin{pmatrix}0&1&2\\1&0&0\\2&0&0\end{pmatrix}
                   \otimes M_n
 \ \sim\ \diag(M_n,M_n,0).
\]
For example the general $x,x$ entry is $6dx$, the $x,y$ entry
is $z$, and the $x,z$ entry is $y+2z$. The other entries follow
from $f_{yy}=6y$, $f_{yz}=x$, $f_{zz}=2x$.
Subtracting twice the second row from the third and the same
multiple of the second column from the third leaves a two by
two permutation block on the coefficient indices.

\begin{lemma}\label{lem:double}
If $I_k(T)=(1)$ then
\[
               I_{2k+1}(\diag(T,T,0))=I_{k+1}(T).
\]
\end{lemma}
\begin{proof}
A nonzero minor on the left has matching numbers of rows and
columns in each copy, and at least one copy contributes an order
at least $k+1$. Expansion gives one inclusion. Conversely each
product of a $k$-minor and a $(k+1)$-minor occurs on separate
copies. Their ideal is $I_k(T)I_{k+1}(T)=I_{k+1}(T)$.
\end{proof}

Apply this with $T=M_n$ and $k=cn+1$. The rank is at least
$2cn+2$ and
\[
                    I_{2cn+3}(\mathcal K_n)=I_{cn+2}(M_n).
\]
The substituted Hessians agree over the overlap of the two
opens as matrices, and the displayed integral matrix gives
their descent. The plane cubics themselves are used only over
their indicated bases. No descent of the curves has been used.

This version uses the whole pencil in a single coordinate
and doubles the rank bound. The directed triangle in
Theorem~\ref{thm:hess} keeps the two arguments separate and
adds only identity pivots to a single copy of the pencil.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\markboth{References}{References}
\begingroup
\linespread{1.03}
\endgroup
\end{document}